\documentclass[11pt,leqno]{amsart}
\PassOptionsToPackage{dvipsnames}{xcolor}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\usepackage{needspace,float,mathrsfs,xurl}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.1em}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[1]

\colorlet{dark}{Ink}\colorlet{teal}{Teal}\colorlet{rust}{Rust}
\colorlet{blue}{Blue}\colorlet{mist}{PaleTeal}\colorlet{muted}{Ink!77}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\newcommand{\result}[2]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[#2]{p.~\pageref*{#2}}}
\newcommand{\bref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\one}{\mathbf1}\newcommand{\E}{\mathbb E}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\hypersetup{pdftitle={Short edges and hard counting in three-level 0/1-polytopes},bookmarksdepth=2}
\title[Short edges and counting]{Short edges and hard counting in three-level 0/1-polytopes}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We disprove Conjecture 23 of Alimohammadi, Anari, Shiragur and Vuong. In dimension $N$ we construct 0/1-polytopes with totally unimodular descriptions in which every edge changes at most 37 coordinates, yet the uniform vertex law has optimal fractional log-concavity parameter of order $1/N$. The same examples have exponentially small edge expansion and zeros at angles of order $1/N$. Every chain with uniform stationary law that changes at most a sufficiently small linear fraction of the coordinates per step takes exponentially long to mix. A second family with the same edge bound makes approximate vertex counting NP-hard even within a factor $\exp(cN)$ for some $c>0$. Both families are three-level with at most three variables per inequality and admit linear-time optimization. The first admits efficient sampling by cluster updates. In any representation of its spin marginal by a product tilt on a binary additive fibre, some edge changes a linear number of visible bits. At two levels and fixed Hamming edge bound $k$, the parameter is at least $1/k$, edge expansion is at least one and vertex counting admits a fully polynomial randomized approximation scheme.
\end{abstract}
\maketitle
An edge of a binary polytope records which bits can change together between two isolated optima of a linear objective. Sampling a vertex gives each possible completion its own weight. Two private bits suffice to make the number of completions vary with a pair of spins even though optimizing those bits contributes only an affine function of the spins. Their four possible fibres account for the gap between two and three levels.

\tableofcontents
\par\newpage
\phantomsection\pdfbookmark[1]{Table of results}{results}
\begin{center}
\textsc{Table of results}
\end{center}
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.14\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Result, proof\\
\midrule
Three levels, totally unimodular inequalities, Hamming edge bound $37$ & Fractional log-concavity and the zero-free angle have order $1/N$. Expansion is exponentially small, and even small linear jumps mix exponentially slowly. & \result{bad}{central}\\[3pt]
Three levels, edge bound $37$, linear-time optimization & Approximating the vertex count within $e^{cN}$ is NP-hard for some $c>0$. & \result{hard}{anti}\\[3pt]
Two levels and edge bound $k$ & The concavity parameter is at least $1/k$ and expansion is at least one. At fixed $k$ there is a randomized approximation scheme. & \result{positive}{levels}\\[3pt]
Two private bits per interaction & Optimization projects to a cube face. The projected count has Ising weights. & \result{edge}{opt}\\[3pt]
Binary additive lift of the spin law & Some edge changes a linear number of visible bits. & \result{lift}{proof:lift}\\[3pt]
\bottomrule
\end{tabularx}\par\endgroup
\medskip

\section{What an edge can detect}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\idx/\cc in {0/0/0/3,0/1/1/4,1/0/2/2,1/1/3/3}{
\begin{scope}[shift={(\idx*3.48,0)}]
\node[dark] at (.78,2.15) {$(a,b)=(\a,\b)$};
\draw[gray!40,dashed] (0,0) rectangle (1.56,1.56);
\ifnum\idx=0 \filldraw[fill=mist,draw=teal,thick](0,0)--(1.56,0)--(0,1.56)--cycle;\fi
\ifnum\idx=1 \filldraw[fill=mist,draw=teal,thick](0,0)rectangle(1.56,1.56);\fi
\ifnum\idx=2 \draw[teal,very thick](0,1.56)--(1.56,0);\fi
\ifnum\idx=3 \filldraw[fill=mist,draw=teal,thick](0,1.56)--(1.56,0)--(0,1.56)--cycle;\fi
\foreach \i in {0,1}{\foreach \j in {0,1}{
\pgfmathtruncatemacro{\ok}{(\i+\j>=\a)&&(\i+\j<=1+\b)}
\ifnum\ok=1 \fill[teal](1.56*\i,1.56*\j)circle(2.9pt);
\else \draw[gray!70](1.56*\i,1.56*\j)circle(2.5pt);\fi}}
\node[rust] at (.78,-.54){$\cc$ completions};
\end{scope}}
\end{tikzpicture}
\caption{Private bits $(u,v)$ obey $a\le u+v\le 1+b$ at fixed literals $a,b$. The two triangles have the same Minkowski sum as the square and the diagonal segment, by \eqref{aff}. Their vertex counts have products $9$ and $8$. Repeating this discrepancy on a regular graph produces a macroscopic fluctuation.}
\label{firstpic}\end{figure}

For a nonempty family $\mathcal F\subseteq\{0,1\}^N$ let $X$ be uniform on $\mathcal F$ and put
\[
 f(z)=\E z^X,\qquad k(\mathcal F)=\max_{[a,b]\text{ edge of }\operatorname{conv}\mathcal F}
 \|a-b\|_1 .
\]
Every member is a vertex. Write $\alpha_*(\mathcal F)$ for the largest $\alpha\in(0,1]$ for which $\log f(z_1^\alpha,\ldots,z_N^\alpha)$ is concave in the positive orthant. Alimohammadi, Anari, Shiragur and Vuong \cite[Conjecture 23]{aasv} ask whether bounded $k$ forces $\alpha_*$ bounded away from zero. The following examples attain the worst order possible for \emph{any} law on the cube.

\begin{theorem}\label{bad}
For every sufficiently large $n$ there are full-dimensional 0/1-polytopes in dimension $N=37n$ given by $O(N)$ totally unimodular inequalities with $k\le37$. Their vertex families satisfy
\[
 \alpha_*=\Theta(N^{-1}),\qquad
 \inf_{f(z)=0,\ z_j\ne0}\max_j|\arg z_j|=\Theta(N^{-1}).
\]
The skeleton has edge expansion at most $e^{-cN}$. There is an absolute $\eta>0$ such that any Markov chain with the uniform stationary law and jumps of Hamming distance at most $\eta N$ has worst-start total variation mixing time at least $e^{cN}$ at tolerance $1/4$. Here and below positive constants may be decreased.
\end{theorem}

\begin{theorem}\label{hard}
For full-dimensional 0/1-polytopes with $k\le37$, at most three variables per inequality and coefficients in $\{0,1,-1\}$, approximation of the number of vertices within $e^{cN}$ is NP-hard for some $c>0$. The instances have $O(N)$ inequalities and linear optimization takes $O(N)$ arithmetic operations. There is no fully polynomial randomized approximation scheme unless $\mathrm{NP}=\mathrm{RP}$.
\end{theorem}

Yang \cite{yang} disproved the general Mihail--Vazirani expansion conjecture. In the construction in \cite[Section 6]{yang}, one bit can influence arbitrarily many pairs. We distribute the dependence over a graph of bounded degree. Guo and Jerrum \cite{gj} establish hardness for general inequality descriptions. Our reduction controls all edge lengths and retains the same local optimization rule in the two regimes. The total unimodularity assertion in Theorem~\ref{bad} concerns the ferromagnetic family.

\section{Optimizing and counting the same fibre}\label{opt}

Take one spin $x_i$ for each vertex of a directed multigraph and two private variables $u_e,v_e$ for each arc $e=ij$. A literal of a spin is the spin or its complement. Impose the unit box and
\begin{equation}\label{box}
 a_e(x_i)\le u_e+v_e\le1+b_e(x_j)
\end{equation}
for any choice of literals $a_e,b_e$. Loops count twice in the degree.

\begin{lemma}\label{edge}
The box with \eqref{box} is integral and full-dimensional. Every edge changes at most $\max(2,1+\Delta)$ bits, where $\Delta$ is the maximum degree. If all literals are uncomplemented the description is totally unimodular.
\end{lemma}
\begin{proof}
All halves give strict feasibility. Order the coefficients of the two private variables as $c\ge d$. At a fixed fractional spin vector the maximum contribution of the pair is
\begin{equation}\label{aff}
 c_+ +\min(c,0)a_e+\max(d,0)b_e,\qquad c_+=\max(c,0).
\end{equation}
Indeed if $c<0$ use the smallest possible sum, if $d>0$ use the largest, and otherwise fill the first position alone. Thus after adding any linear spin cost, the maximizing spins form a subcube. Each Boolean maximizing spin vector admits a Boolean optimal completion, proving integrality by exposing vertices.

Expose an edge. If the spins are fixed, the face is a product and only one pair can vary. Otherwise the spin subcube contains precisely two Boolean vectors, differing at a single site. Each must have a unique completion. The two local optima at each incident pair stay unique under a sufficiently small generic perturbation of the \emph{local} costs with the spins fixed. The three choices in \eqref{aff} either fix the pair or toggle a single bit. This proves the bound even at ties.

With positive literals write the two rows, up to signs, as $u_e+v_e-x_i$ and $u_e+v_e-x_j$. On removing each duplicate column $v_e$ the constraint matrix is a transposed directed incidence matrix. Duplicating columns, reversing signs and adjoining box rows preserve total unimodularity.
\end{proof}

For binary spins the matrix of numbers of completions, indexed by the values of the two literals, is
\begin{equation}\label{counts}
 C=\begin{pmatrix}3&4\\2&3\end{pmatrix},
 \qquad C_{ab}=3\,(\sqrt2)^{b-a}\rho^{\one_{\{a\ne b\}}},\qquad
 \rho=\frac{\sqrt8}{3}.
\end{equation}
The determinant $1$ measures the failure of the counts to separate. In a balanced orientation the powers of $\sqrt2$ cancel in the product over arcs. For positive literals and $m$ arcs this gives
\[
 |\mathcal F|=3^m Z,\qquad Z=\sum_{x\in\{0,1\}^n}\rho^{|\partial x|},
\]
where $|\partial x|$ counts arcs whose spins disagree. The spin marginal is the zero-field ferromagnetic Ising law with these weights.

The two fibre products in Figure~\ref{firstpic} give the interaction ratio $9/8$ on each pair of opposite arcs.

\section{A lower bound on every regular graph}\label{lower}

Let $D=36$ and $\theta=(1-\rho)/(1+\rho)$. The numerical choice is determined by $(D-1)\theta>1$, equivalently $\rho<17/18$. For $K_{ab}=\rho^{\one_{\{a\ne b\}}}$ put
\[
 h=(1+t,1-t)^\top,\qquad a=Kh/\sqrt{h^\top Kh},\qquad R(t)=a_0^D+a_1^D.
\]
At $t=0$ this gives $R(0)=2((1+\rho)/2)^{D/2}$.

\begin{lemma}\label{uniform}
For some fixed $t_*\in(0,1)$, every $D$-regular multigraph on $n$ sites satisfies $Z\ge R(t_*)^n$ with $R(t_*)>R(0)$.
\end{lemma}
\begin{proof}
The ratio is
\[
 \frac{R(t)}{R(0)}=
 \frac{(1+\theta t)^D+(1-\theta t)^D}{2(1+\theta t^2)^{D/2}} .
\]
The coefficient of $t^2$ is $D\theta((D-1)\theta-1)/2>0$. Its derivative has the sign of
\[
 (1-t)(1+\theta t)^{D-1}-(1+t)(1-\theta t)^{D-1},
\]
which is negative at one. At an interior maximizer $t_*$ the vanishing derivative gives $h_i\propto a_i^{D-1}$.

Since $K$ is positive definite, $K-aa^\top$ is positive semidefinite of rank one with kernel containing $h$. Write $K_{ij}=a_i a_j(1+w_iw_j)$. Under $\pi_i=a_i^D/R(t_*)$ the variable $w$ is centred since $\sum h_i a_i w_i=0$. Expanding the product with independent spins of law $\pi$ gives
\[
 \frac{Z}{R(t_*)^n}=\sum_{A\subseteq E}\prod_{v}\E_\pi w^{\deg_A(v)} .
\]
Every even moment is nonnegative. For a centred two-point variable the odd moments of orders at least three have the same weak sign, by substituting the mean-zero identity. Each term has an even number of odd degrees and vanishes if any degree is one. The empty term gives the lower bound.
\end{proof}

\section{A central cut of exponentially small mass}\label{central}

Match $18$ outgoing half-edges per site to $18$ incoming half-edges per site by a uniform bijection. Write $m=18n$, $p=n^{-1}\sum x_i$ and $y$ for the proportion of arcs going from a one to a zero. By balance the opposite proportion is also $y$. For fixed spins the probability of a given $y$ is
\[
 \frac{\binom{mp}{my}\binom{m(1-p)}{my}}{\binom{m}{mp}} .
\]
Indeed the images of the outgoing half-edges of ones form a uniform subset of size $mp$. Multiply by $\binom n{np}\rho^{2my}$ to get the expected weight of the type $(p,y)$.

Let $H$ be Shannon entropy in nats and $h(p)=H(p,1-p)$. The log of this expectation divided by $n$ equals
\[
 \Phi(p,y)=h(p)+18\{H(p-y,y,y,1-p-y)-2h(p)+2y\log\rho\}
\]
up to $O(\log(n+1)/n)$ uniformly, by the binomial entropy bounds. At $p=1/2$ the maximum over $0\le y\le1/2$ occurs at $y=\rho/(2(1+\rho))$ by differentiation and equals $\log R(0)$. Lemma~\ref{uniform} leaves a strict gap to $\log R(t_*)$. By continuity on the compact type triangle there are constants $\delta,\epsilon>0$ such that
\[
 \sup_{|p-1/2|\le\delta}\Phi(p,y)\le\log R(t_*)-3\epsilon .
\]
Summing over polynomially many types and using Markov's inequality now gives, with probability at least $1-e^{-\epsilon n}$ over the graph,
\begin{equation}\label{gap}
 \Pr_{\mathcal F}\{|p-1/2|\le\delta\}\le e^{-\epsilon n}
\end{equation}
for all large $n$. The denominator estimate held for every pairing. Fix such a graph for the rest of the proof.

\subsection{Expansion and mixing}

Spin complementation preserves the marginal, so $A=\{p<1/2\}$ has mass between $1/2-e^{-\epsilon n}$ and $1/2$. Every skeleton edge crossing the cut starts in the strip in \eqref{gap} for large $n$. At most $\sum_{j\le37}\binom Nj$ edges meet a vertex. Thus the number of edges leaving $A$ divided by $|A|$ is exponentially small. The same strip contains every departure from $A$ by a move of at most $\delta n$ bits. Start a stationary chain conditioned on $X_0\in A$. The probability of leaving by time $s$ is at most $s e^{-\epsilon n}/\Pr(A)$, by a union bound in stationarity before conditioning. A mixture over starting vertices gives the claimed worst-start bound without reversibility.

\subsection{Curvature and complex zeros}

Under an arbitrary positive field, the Hessian of $\log f(z^\alpha)$ after congruence by $\diag(z)$ equals
\[
 \alpha^2\Cov(X)-\alpha\diag(\E X),
\]
where the tilt is $z^{\alpha X}$. Cauchy--Schwarz gives $\Cov(X)\preceq N\diag(\E X)$ for every law on the cube. At unit field the spin sum has variance at least $n^2\delta^2(1-e^{-\epsilon n})$ and mean $n/2$. Testing on the spin indicator gives the matching upper order on $\alpha_*$.

For a zero put $g(t)=\E\cos(t(p-1/2))$. The characteristic function of $p-1/2$ is real by symmetry. If $g$ were nonnegative throughout $[-T,T]$ for $T\ge2$, then
\[
 \cos(1/2)\le\int_{-T}^{T}(1-|t|/T)g(t)\,dt
 =\E\left[T\left(\frac{\sin(T(p-1/2)/2)}{T(p-1/2)/2}\right)^2\right]
 \le Te^{-\epsilon n}+\frac4{T\delta^2}.
\]
Use $[-1,1]$ for the lower bound. First take $T$ large and then $n$ large. A zero with $0<t\le T$ follows. Set the spin variables to $e^{it/n}$ and the others to one. Conversely all monomials have positive real part when the maximum absolute argument is less than $\pi/(2N)$. This proves Theorem~\ref{bad}.

\subsection{Global sampling and counting}

For the family in Theorem~\ref{bad} sample the spins by the Swendsen--Wang dynamics. Delete loops, which contribute one to $Z$. On each equal-spin edge independently retain the edge with probability $1-\rho$, and recolour the components by independent fair spins. The two conditional steps preserve the required spin law by expanding each edge weight as $\rho+(1-\rho)\one_{\{x_i=x_j\}}$. The polynomial mixing theorem of Guo and Jerrum \cite{rc} applies at this fixed ferromagnetic parameter. Parallel edges are independent bond trials, equivalently one edge with the corresponding combined retention probability. Conditional on the spins fill each private pair independently and uniformly from its permitted set. This step preserves the total variation error.

The same sampler gives approximate counting by adding edges one at a time. At every step the partition function ratio is the expectation of an edge weight between $\rho$ and one under the preceding graph. Estimate each of the $m$ ratios to relative tolerance $\varepsilon/(4m)$ with failure probability at most $1/(4m)$ by independent bounded samples with total variation bias below $\rho\varepsilon/(16m)$. Concentration and multiplication starting from $2^n$ give a fully polynomial randomized approximation scheme for $3^m Z$. The algebraic bond probability can be rounded with total error below the sampling tolerance by summing the errors over polynomially many trials.

\section{Hard counting with the same edge bound}\label{anti}

Start with any simple $36$-regular graph. Each connected component has an even number of edges. Colour an Euler tour alternately red and blue, so each vertex has 18 edges of each colour. Orient edges arbitrarily. On red edges take $(a,b)=(x_i,1-x_j)$ and on blue edges take $(1-x_i,x_j)$. In \eqref{counts} the exponents of $\sqrt2$ are now $1-x_i-x_j$ and its negative. They cancel, giving
\[
 |\mathcal F|=3^m\sum_x\rho^{|\{ij:x_i=x_j\}|}
 =3^m\rho^{m/2}\sum_{\sigma\in\{-1,1\}^n}
 \exp\left(\beta\sum_{ij}\sigma_i\sigma_j\right),\qquad
 \beta=\tfrac12\log\rho<0 .
\]
The prefactor is computable, and equals $(3\sqrt8)^{m/2}$. The tree is bipartite, so reversing alternate levels turns the interaction ferromagnetic. The recursion for a magnetization sent up a branch is
\[
 t\longmapsto\tanh(35\operatorname{arctanh}(\theta t)).
\]
It follows by multiplying the 35 likelihood ratios $(1+\theta t)/(1-\theta t)$. The slope at zero exceeds one and the map is increasing with value below one at one. Plus and minus boundary conditions therefore have distinct limits. Sly and Sun \cite[Theorem 2 and the stronger hardness statement following it]{ss} give exponential-factor hardness in this regime. As $N=37n$, Lemma~\ref{edge} now proves Theorem~\ref{hard}.

A polynomial-time sampler to arbitrary inverse-polynomial total variation error on this class and its coordinate faces would give an approximation scheme. At each step estimate both probabilities of the next bit and pin the empirically larger one. With absolute errors at most $\varepsilon/(20N)$ throughout, each chosen probability is at least $1/3$ and their product estimates the reciprocal count to relative error at most $\varepsilon$ for $0<\varepsilon<1$. Independent sampling, a bias below half the error allowance and a union bound give this event with probability at least $3/4$. The conditional law is uniform on the pinned face. Faces retain the edge bound and the description by inequalities.

\section{Homogeneous laws and the obstruction to exchange}\label{exch}

The affine embedding $X\mapsto(X,\one-X)$ gives constant weight $N$ and doubles edge lengths. The spin test and the complex zero still apply. Choose one of the $N$ present labels uniformly. Under the input conditioned on $A$ the mean of the output test taking values $+1,-1$ on the positive and complementary spin labels and zero elsewhere differs from its original mean by at least $(2\delta-o(1))/37$. The input relative entropy is $\log(1/\Pr(A))\to\log2$. By Pinsker's inequality the output relative entropy stays bounded below by a positive constant. Thus even one retained particle can preserve a fixed fraction of the information.

The distinction with additive constraints is visible in two independent samples. We give the argument since it localizes the missing hypothesis. Let $U,V$ be independent copies of a binary word with any law. Suppose their disagreements admit a random partition such that swapping the two words on any part preserves the joint law of the words and partition. If $L$ is the largest number of visible coordinates in one part, with zero for an empty partition, then for every vector $b$ on the visible coordinates
\begin{equation}\label{var}
 2\Var(b\cdot U)=\E\sum_{B}\left(\sum_{i\in B}b_i(U_i-V_i)\right)^2
 \le \E\left[L\sum_i b_i^2(U_i-V_i)^2\right].
\end{equation}
The cross terms vanish by flipping one part. In particular $L\le k$ implies $\Var(b\cdot U)\le k\sum b_i^2\Var U_i$.

\begin{proposition}\label{lift}
For any projection onto the spin coordinates of Theorem~\ref{bad} from a binary additive fibre $\{u:Mu=b\}$ with an arbitrary product tilt, some edge of the fibre changes $\Omega(n)$ \emph{visible} bits. More generally, under any exchange-invariant partition as in \eqref{var} a part of linear visible size occurs with probability bounded below.
\end{proposition}
\phantomsection\label{proof:lift}\begin{proof}
The second claim follows on taking all spin coefficients one, since $n\E L\ge 2n^2\delta^2(1-o(1))$ and $L\le n$.

For the first, on a disagreement set $D$ the signed column sum $\sum_{i\in D}(U_i-V_i)M_i$ vanishes. If there is a nonempty proper zero subsum, choose one uniformly and recurse independently on it and its complement until no split is possible. The probability of a specified splitting tree is unchanged by flipping a terminal part. Indeed at any ancestor $S$ the number of allowed splits is the number of binary subwords on $S$ with the prescribed partial sum $M_SU_S$, minus two. That sum stays fixed. Both product weights together are unchanged as well. Each terminal pair of subwords gives an edge, since pinning every other coordinate to the first word leaves just the two choices. Apply the second claim.
\end{proof}

Here projection means retaining coordinates and taking the induced law. The proposition allows arbitrary hidden bits. In particular a representation by adding binary slack variables with uniformly bounded visible edge changes cannot recover the uniform law of Theorem~\ref{bad} by a product tilt.

\section{The distinction between two and three levels}\label{levels}

Call a polytope $l$-level if the slack of each facet takes at most $l$ values on its vertices. Every defining row of \eqref{box} has slack in $\{0,1,2\}$ on the vertices, and box rows have binary slack. Thus both main theorems hold for three-level polytopes. We give the positive result at two levels to make the boundary precise.

\begin{theorem}\label{positive}
Every two-level 0/1-polytope with Hamming edge bound $k\ge1$ satisfies $\alpha_*\ge1/k$ and has edge expansion at least one when nontrivial. For fixed $k$, a rational inequality description suffices for a fully polynomial randomized approximation scheme for its number of vertices.
\end{theorem}
\begin{proof}
Adjoin each normalized facet slack as a binary coordinate. The extended vertices are precisely the binary solutions of the equations for these slacks together with the affine hull equations. Indeed nonnegative slacks give membership and every binary point in the polytope is a vertex. This affine embedding preserves all edges. Apply the splitting argument of Proposition~\ref{lift} to two independent vertices, giving each slack coordinate field one and allowing arbitrary positive fields on the original coordinates. Each part changes at most $k$ original coordinates. Formula \eqref{var} gives $\Cov(X)\preceq k\diag(\E X)$ in every tilt, which is the required Hessian inequality.

For expansion use uniform vertices $U,V$. Given the orbit of the part flips, the orientations are independent fair signs. For a real function $g$ on vertices, flipping every sign carries $U$ to $V$. On the sign cube the mean squared difference under this operation is at most the sum of mean squared differences under the individual flips. In the orthogonal expansion in sign monomials the former counts odd degrees and the latter counts each monomial with its degree. Therefore
\[
 2\Var g(U)\le \E\sum_{B}(g(U)-g(U^B))^2 .
\]
Given $U$, the probability that a specified part $B$ occurs is at most $1/2$. Indeed every possible $V$ permitting that part differs from $U$ everywhere on $B$, and $V\mapsto V^B$ injects those vertices into a disjoint set of vertices. The argument uses the full extended coordinates. Each enabled part gives a distinct neighbour, so the last expectation is bounded by $|\mathcal F|^{-1}\sum_{\{u,v\}\text{ edge}}(g(u)-g(v))^2$. Testing indicators gives boundary size at least $2|A|(1-|A|/|\mathcal F|)$ for every vertex set $A$.

For computation use the original coordinates. Make a lazy walk that otherwise proposes a uniform nonempty subset of at most $k$ bits and accepts its flip whenever feasible. Its graph contains every edge, so the preceding inequality gives spectral gap at least $1/\sum_{j=1}^k\binom Nj$. Uniform stationarity and $|\mathcal F|\le2^N$ give polynomial time to any inverse-polynomial total variation tolerance by the $L^2$ bound. Coordinate faces inherit the hypotheses since each of their facets is induced by a facet of the original polytope. A starting vertex on a nonempty face is found by rational linear programming, for example by successively minimizing and fixing coordinates. The pinning procedure of Section~\ref{anti} finishes the approximation scheme. No list of facets or slack variables is needed to implement the walk.
\end{proof}

\begin{question}
What is the smallest fixed Hamming edge bound for which $\inf\alpha_*=0$ over all dimensions? In particular, does a positive bound hold at length two for arbitrary 0/1-polytopes?
\end{question}

\end{document}